\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Exceptional times for nearest-neighbour exclusion percolation on the triangular lattice}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\title{Exceptional times for nearest-neighbour exclusion\\ percolation on the triangular lattice}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
In critical site percolation on the triangular lattice, let each unordered
neighbouring pair exchange its states at rate $1/6$. Almost surely the
times when an infinite open cluster exists have Hausdorff dimension
$31/36$. The proof compares two-time one-arm probabilities with those
for independent site refreshment. The key is that a fixed block has two
configurations with the same particle count that minimize and maximize
the connection indicator for every exterior configuration. This permits
a blockwise comparison after averaging over the other blocks. A resolvent
inequality transfers the estimate to nearest-neighbour exchanges.
\end{abstract}

\section{The result}
Use coordinates $\Z^2$ for the triangular lattice $\T$, with neighbour
differences $\pm(1,0)$, $\pm(0,1)$ and $\pm(1,-1)$. The initial states are
independent fair bits, with $1$ denoting open. Each unordered neighbouring
pair has an independent Poisson clock of rate $1/6$, independent also of
the initial states. At a ring, exchange the two states. Write $X_t$ for
the right-continuous process and set
\[
 E=\{t\ge0:\text{the open subgraph of } X_t
                   \text{ has an infinite component}\}.
\]
\begin{theorem}\label{thm:main}
Almost surely $\dim_{\rm H}(E\cap[0,1])=\dim_{\rm H} E=31/36$.
In particular, there are exceptional times almost surely.
\end{theorem}

Garban and Vanneuville \cite[Definition 1.2(2) and Section 6,
question 2]{GV} singled out this nearest-neighbour case. They proved
existence for certain long-range kernels and the upper bound $31/36$
on $\T$ for every symmetric transition kernel. Theorem~\ref{thm:main}
settles the nearest-neighbour case on $\T$. The full range of kernels
and both lattices of their Conjecture~1.7 remain outside the scope of
the theorem.

Write $Y$ for stationary dynamical percolation in which each bit is
independently replaced by a fresh fair bit at rate one. For a stationary
process $Z$ and a bounded real cylinder function $f$, set
\[
 C_Z(f,t)=\E[f(Z_0)f(Z_t)] .
\]
All our processes have the same product equilibrium law. Inner products
on configurations use this law, including on any finite set of sites.
We first compare the two dynamics on specially aligned boxes, then
use the radial estimate for $Y$ of Garban, Pete and Schramm \cite{GPS}.

\section{Two configurations of a block}
Tile the lattice by translates of $\{0,\ldots,6\}^2$ by $7\Z^2$.
For $n\ge1$, let $D_n=[-7n,7n-1]^2\cap\Z^2$, a union of whole tiles.
Write $\partial_{\rm in}D_n$ for its vertices with a neighbour outside.
Let $f_n$ indicate an open connection from $0$ to $\partial_{\rm in}D_n$
inside $D_n$, and let $p_n=\E f_n$. In this section fix $n$ and write
$f=f_n$.

A block $B$ is one tile of $D_n$. Its rim consists of the $24$ sites
on its four sides and its interior contains $25$ sites. Denote by $a_B$
the configuration with exactly $24$ fixed interior sites open and by
$b_B$ the one with exactly the rim open.
\begin{lemma}\label{lem:rim}
For every exterior $\xi$ and every configuration $x$ of $B$,
\[
 f(a_B,\xi)\le f(x,\xi)\le f(b_B,\xi).
\]
\end{lemma}
\begin{proof}
The origin is a tile corner, and every site of $\partial_{\rm in}D_n$
lies on the rim of its tile. No edge goes directly from the interior
of a block to its exterior. Thus with the rim closed, a path witnessing
$f$ must avoid the block. With the rim open, every excursion into its
interior can be replaced by a walk along the connected rim. The two
values in the lemma therefore equal the values for an entirely closed
and an entirely open block, respectively. Monotonicity gives the claim.
\end{proof}

\begin{lemma}\label{lem:local}
Let $K,L$ be doubly stochastic matrices on a set of $M$ states. Suppose
$h$ is a real function with minimum at $a$ and maximum at $b$. If
\[
 \max_x\sum_{y\ne x}L(x,y)\le K(a,b)/M,
\]
then $\ip{h}{Kh}\le\ip{h}{Lh}$ for the uniform inner product.
\end{lemma}
\begin{proof}
For either matrix $P$,
\[
 2M\ip{h}{(I-P)h}=\sum_{x,y}P(x,y)(h(x)-h(y))^2.
\]
The right side for $L$ is at most $K(a,b)(h(b)-h(a))^2$,
which is a single summand for $K$.
\end{proof}

Let $U$ be the process that independently at each block, at rate
$\gamma>0$, applies a uniform random permutation to its sites. Sites
outside $D_n$ stay fixed. Set $N=49$, $M=2^N$ and
\[
 \delta(t)=1-e^{-\gamma t},\qquad v(t)=\frac{\delta(t)}{NM^2}.
\]
\begin{proposition}\label{prop:block}
For every $\gamma>0$ and $t\ge0$,
\[
 C_U(f,t)\le C_Y(f,v(t)).
\]
\end{proposition}
\begin{proof}
Let $K_B$ be the time-$t$ transition matrix of $U$ on $B$ and $L_B$
the time-$v(t)$ transition matrix of $Y$ there. These matrices are
symmetric and doubly stochastic. After any positive number of block
permutations the configuration is uniform given its count. Thus
\[
 K_B(a_B,b_B)=\frac{\delta(t)}{\binom{49}{24}}\ge\frac{\delta(t)}M,
 \qquad
 \sum_{y\ne x}L_B(x,y)\le1-e^{-Nv(t)}\le\frac{\delta(t)}{M^2}.
\]
The bound for $L_B$ uses the probability that at least one clock rings
in $B$.

Regard each matrix as acting on its own coordinates in $D_n$.
Starting with the product of the $K_B$, replace the factors by the
$L_B$ one at a time. At the replacement of $B$, let $S$ be the product
of the transition operators on all the other blocks, each run for
half its current time. Then $S$ is self-adjoint, commutes with both
operators on $B$, and its square is the product of the other factors.
Consequently the quadratic forms before and after this step are
\[
 \ip{Sf}{K_B Sf}\quad\text{and}\quad\ip{Sf}{L_B Sf}.
\]
For fixed exterior $\xi$, the function $x\mapsto (Sf)(x,\xi)$
is an average of $f(x,\xi')$ with weights independent of $x$.
By Lemma~\ref{lem:rim} its minimum and maximum are still attained
at $a_B$ and $b_B$. Apply Lemma~\ref{lem:local} and average over
$\xi$. Each replacement can only increase the form, proving the result.
\end{proof}

\section{From block permutations to exchanges}
\begin{proposition}\label{prop:res}
There is a fixed $\gamma>0$ such that for every $n\ge1$, every real
function $g$ on the configurations of $D_n$, and every $t>0$,
\[
 (1-e^{-1})C_X(g,t)
 \le \int_0^\infty e^{-u} C_U(g,tu)\,du.
\]
\end{proposition}
\begin{proof}
First restrict $X$ to a finite box $\Lambda$ containing $D_n$,
retaining only edges with both endpoints in $\Lambda$. Write $A$ for
the negative generator there and $T_e$ for the operator interchanging
the two coordinates of an edge $e$. Then
\[
 A=\tfrac16\sum_{e\subset\Lambda}(I-T_e),\qquad
 \ip{h}{(I-T_e)h}=\tfrac12\|h-T_e h\|_2^2.
\]
Let $Q_B$ average over all permutations of $B$. It is the orthogonal
projection onto functions of the exterior and the number of open sites
in $B$. The negative generator of $U$ on this box is
$H=\gamma\sum_{B\subset D_n}(I-Q_B)$, summing over our tiles.

On one tile the internal edge transpositions generate all permutations,
since the tile is connected. Indeed, a transposition of two endpoints
of a path is obtained by moving along the path and returning along all
but the last edge. Thus on each fixed-count slice the internal form
vanishes exactly on constants. On any slice of size at least two, its
minimum over mean-zero unit vectors is positive by compactness.
Take $\gamma$ to be the minimum of these finitely many positive numbers
for a single tile, with edge rates $1/6$. Singleton slices contribute
zero to both forms. Conditioning on the exterior and the count in
each tile, then summing and discarding all remaining nonnegative edge
terms, yields $A\ge H\ge0$ in quadratic-form order.

For a nonnegative self-adjoint matrix $F$, completing the square gives
\[
 \ip{g}{(I+tF)^{-1}g}
 =\sup_h\{2\ip{g}{h}-\|h\|_2^2-t\ip{h}{Fh}\}.
\]
The expression decreases when $H$ is replaced by $A$. By diagonalization
it also equals
$\int_0^\infty e^{-u}\ip{g}{e^{-tuF}g}\,du$.
The latter inner product is nonnegative and nonincreasing in $u$,
being a sum of decaying or constant exponentials with nonnegative
coefficients. Restricting the integral for $A$ to $[0,1]$ proves the
proposition in finite volume. This argument compares resolvents
and requires no order between the two heat semigroups.

To pass to the limit, couple the boxes to the full process by common
initial bits and clocks. For a fixed site and a horizon $T$, the
probability of a walk of $m$ successive rings in increasing or in
decreasing time order, for either order fixed in advance, is at most
\[
 6^m (T/6)^m/m! = T^m/m!.
\]
For each of the at most $6^m$ spatial walks, superpose the clocks
on its $k$ distinct edges. Given their total count $J$, each ordered
$m$-tuple of occurrences matches the edge labels with probability
$k^{-m}$. Since $J$ is Poisson of mean $kT/6$, the expected number of
matches is $\E\binom Jm k^{-m}=(T/6)^m/m!$, even for repeated edges.
This excludes infinite time-ordered walks simultaneously at every
site and every integer horizon almost surely. Tracing the bits of
$D_n$ backwards from time $t$ therefore uses a finite region almost
surely. The finite-box correlations converge by bounded convergence,
whereas the right side is unchanged by enlarging $\Lambda$.
\end{proof}

\section{Two-time radial estimates}
We use the standard planar embedding of $\T$, with unit edges and
sites represented by hexagonal cells. Write $F_r$ for the indicator of
an open arm from the boundary of $[-1,1]^2$ to the boundary of
$[-r,r]^2$ in this embedding, and write $\alpha_1(r)=\E F_r$.
For every $\beta>5/36$, the independent refresh estimate is
\begin{equation}\label{eq:gps}
 C_Y(F_r,w)\le c_\beta\alpha_1(r)^2 w^{-\beta}
 \qquad(0<w\le1,\ r\ge 2).
\end{equation}
Here and below the constants are independent of the box size. To
specify the input precisely, \cite[Section 9, (9.1)--(9.2) and the
proof of Theorem 1.4]{GPS} bounds the ratio to $\alpha_1(r)^2$ by
a constant times $1/\alpha_1(\rho(1/w))$. The function $\rho(z)$
is the least positive integer $j$ with $j^2\alpha_4(j)\ge z$, where
$\alpha_4$ denotes the alternating four-arm probability. The triangular
lattice estimates $\alpha_4(j)=j^{-5/4+o(1)}$ and
$\alpha_1(j)=j^{-5/48+o(1)}$ give
$\rho(z)=z^{4/3+o(1)}$ and hence \eqref{eq:gps}.
Indeed the defining inequality holds at $\rho(z)$ and fails one
integer earlier. The convention in \cite[(9.1)]{GPS}, with multiplier
$e^{-kw}$ on degree $k$, is precisely rate-one refreshment.

To transfer \eqref{eq:gps} to $D_n$, choose integral radii
$r_n,R_n$ both comparable to $n$ such that the inner boundary of
$D_n$ lies strictly beyond the smaller square and all cells of
$D_n$ lie strictly inside the larger one. This is possible for large
$n$ by equivalence of the planar and lattice coordinate norms.
An open path witnessing $f_n$ yields $F_{r_n}=1$. Conversely, take
a fixed finite connected set of sites containing $0$ and every site
whose cell meets $[-1,1]^2$. If its $k$ sites are open, an arm
witnessing $F_{R_n}$ connects the origin to the exterior of $D_n$,
so its first exit gives $f_n=1$. Forcing these sites open only increases
the probability of an arm. Thus
\[
 p_n\ge 2^{-k}\alpha_1(R_n)\ge c\,\alpha_1(r_n).
\]
The second inequality uses the bounded ratio of radii, the annulus
lower bound and quasi-multiplicativity \cite[(2.1)--(2.2)]{GV}.
The two-time upper inclusion and this lower bound prove
\begin{equation}\label{eq:iid}
 C_Y(f_n,w)\le c'_\beta p_n^2 w^{-\beta}
 \qquad(0<w\le1).
\end{equation}
Finitely many small boxes are absorbed into the constant.

\begin{proposition}\label{prop:pointwise}
For $5/36<\beta<1$ there is a constant $d_\beta$ such that
\[
 C_X(f_n,t)\le d_\beta p_n^2 t^{-\beta}
 \qquad(0<t\le1,\ n\ge1).
\]
\end{proposition}
\begin{proof}
Use the fixed $\gamma$ of Proposition~\ref{prop:res}. For $w>0$,
$1\ge v(w)\ge c_0\min(w,1)$ with
$c_0=(1-e^{-\gamma})/(NM^2)>0$. By the two propositions above and
\eqref{eq:iid},
\begin{align*}
 (1-e^{-1}) C_X(f_n,t)
 &\le\int_0^\infty e^{-u} C_Y(f_n,v(tu))\,du\\
 &\le c'_\beta c_0^{-\beta} p_n^2
     \int_0^\infty e^{-u}\big(1+(tu)^{-\beta}\big)\,du.
\end{align*}
The last integral is $1+t^{-\beta}\Gamma(1-\beta)$.
\end{proof}

\section{Exceptional times}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $0<s<31/36$ and choose $5/36<\beta<1-s$. We give the
energy argument explicitly to identify the times of the right-continuous
process. On $[0,1]$ put
\[
 d\mu_n(t)=p_n^{-1}f_n(X_t)\,dt,\quad M_n=\mu_n([0,1]),\quad
 I_s(\mu)=\iint |t-u|^{-s}\,d\mu(t)d\mu(u),
\]
using value $+\infty$ on the diagonal. By the absence of infinite
time-ordered walks proved above, tracing labels backwards and forwards
gives inverse permutations for any fixed time interval, simultaneously
for all intervals on a full-probability clock event. Conditioning on the
clocks therefore preserves the product law at each endpoint. Independent
clock increments then give stationarity. All the cylinder observables
here have finitely many jumps on $[0,1]$. By Proposition~\ref{prop:pointwise},
$\E M_n=1$ and
\[
 \E M_n^2\le \E I_s(\mu_n)
 =2p_n^{-2}\int_0^1 (1-t)t^{-s} C_X(f_n,t)\,dt
 \le 2d_\beta\int_0^1 t^{-s-\beta}\,dt=:D<\infty .
\]
Cauchy--Schwarz gives $\Prob(M_n\ge1/2)\ge1/(4D)$, while
$\Prob(I_s(\mu_n)>8D^2)\le1/(8D)$. The event $G$ that
$M_n\ge1/2$ and $I_s(\mu_n)\le8D^2$ simultaneously for infinitely
many $n$ has probability at least $1/(8D)$ by taking tail unions.

On $G$ the corresponding measures have bounded masses, as
$M_n^2\le I_s(\mu_n)$. A subsequence converges weakly to a measure
$\mu$ of mass at least $1/2$. Truncating the energy kernel at finite
levels gives continuous bounded kernels. Weak convergence of product
measures and monotone convergence yield $I_s(\mu)\le8D^2$.
In particular $\mu$ is atomless.

Let $t$ be in the support of $\mu$ and exclude the countable set of
ring times. By the weak convergence lower bound for open neighbourhoods,
there exist $n_j\to\infty$ and $t_j\to t$ with $f_{n_j}(X_{t_j})=1$.
Every fixed finite ball has only finitely many incident rings, so its
configuration at $t_j$ eventually equals that at $t$. Truncating the
paths at their first hit of the boundary of the ball shows that $0$
connects to arbitrarily large distances at $t$. Thus $\mu$ gives full
mass to times in $E\cap[0,1]$. Discarding the ring times costs no mass.

The potential $\int |u-t|^{-s}\,d\mu(u)$ is finite for $\mu$-almost
every $t$. On a positive-mass Borel subset of the support outside
the ring times it is bounded by some finite $L$. An interval meeting
that subset has mass at most $L$ times its diameter to the power $s$,
by evaluating at a point of intersection. Summing over covers gives
$\dim_{\rm H}(E\cap[0,1])\ge s$ on $G$ outside a null set.

Group each initial bit with the three clocks in the positive directions
$(1,0),(0,1),(1,-1)$ from that vertex. These groups are independent
and identically distributed. Their translation action is ergodic,
since events specified on finitely many groups become independent
under large translations and general events can be approximated by
such events in probability. The union of all lattice translates of
$G$ has probability one. Each translate gives the same lower bound
for $E$, since the location of the infinite cluster is unrestricted.
Intersecting these full-probability events for a sequence $s\uparrow
31/36$ proves the lower bound. Finally, the matrix
$K(x,y)=\mathbf 1_{\{x\sim y\}}/6$ is symmetric with row sums one
and zero diagonal. The upper bound $\dim_{\rm H} E\le31/36$ follows
from \cite[Proposition 3.3]{GV}.
\end{proof}

\paragraph{Related local identities.}
Shmalo \cite[Lemma 8.1]{Shmalo} reroutes paths along a six-site ring
to obtain a crossing identity valid for every exterior configuration,
in a study of spectral and pivotal sets. Lemma~\ref{lem:rim} uses
rerouting on a larger block to put two extremal configurations in
a single particle-number class. It is the transition between these
states that gives the two-time comparison.

\paragraph{Scope of the formalization.}
The accompanying Lean~4 files address finite parts of the argument,
including routing on a connected rim, comparison of finite product
kernels and order reversal for resolvents. They do not formalize
the full probabilistic theorem, the infinite-volume limit, the
percolation estimates or the Hausdorff dimension argument.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria. OpenAI
Codex with GPT models developed the arguments in this paper, wrote the
manuscript and the Lean code, and conducted the internal reviews.
There has been no independent human verification.

\end{document}